\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\diag}{diag}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\eps}{\varepsilon}
\newcommand{\wtO}{\widetilde O}

\title{Diameter-Free Pointwise Gaussian KDE\\
in Near-Additive Query Time\thanks{This work was produced within the Bolzano project (\url{https://bolzano.app}), using AI systems for mathematical research and manuscript preparation. The listed authors contributed to the project and the preparation of this release. The manuscript received only limited human checking.}}
\author{Mat\v{e}j Kripner \qquad V\'{a}clav Rozho\v{n} \qquad Robert \v{S}\'{a}mal\\[0.4em]
Martin \v{S}indel\'{a}\v{r} \qquad Adri\'{a}n Z\'{a}me\v{c}n\'{i}k}
\date{}

\hypersetup{
  pdftitle={Diameter-Free Pointwise Gaussian KDE in Near-Additive Query Time},
  pdfauthor={Matěj Kripner, Václav Rozhoň, Robert Šámal, Martin Šindelář, Adrián Zámečník},
  pdfsubject={A norm-uniform Fastfood variance bound for pointwise Gaussian kernel-density estimation},
  pdfkeywords={Gaussian KDE, random Fourier features, Fastfood, structured random features, Walsh--Hadamard transform}
}

\usepackage{xcolor}

\definecolor{BolzanoInk}{HTML}{24445C}
\hypersetup{colorlinks=true,linkcolor=BolzanoInk,citecolor=BolzanoInk,
  urlcolor=BolzanoInk,pdfauthor={Matěj Kripner, Václav Rozhoň, Robert Šámal, Martin Šindelář, Adrián Zámečník},pdflang={en-US}}
\let\BolzanoBibliography\thebibliography
\renewcommand{\thebibliography}[1]{\BolzanoBibliography{#1}\raggedright}
\begin{document}
\maketitle

\begin{abstract}
Wagner asked whether Gaussian kernel density estimation in $\mathbb R^d$
admits query time $\widetilde O(d+\eps^{-2})$ without dependence on the
diameter of the data. We answer this affirmatively for each fixed query: a
randomized data structure answers a query to additive error $\eps$ with
probability $1-\delta$ in time
$O((d+\eps^{-2})\log(d+1)\log(2/\delta))$, independently of the number of
data points and of their diameter. The key ingredient is a variance bound
for a Fastfood-type structured Fourier block that holds uniformly in the
norm of the displacement.
\end{abstract}

\section{Introduction}

\subsection{Background and the source problem}

For a nonempty finite dataset $X\subset\R^d$ and bandwidth $\sigma>0$, the
Gaussian kernel mean at a query $y$ is
\[
 K_X(y)=\frac1{|X|}\sum_{x\in X}k_\sigma(x,y),
 \qquad k_\sigma(x,y)=\exp(-\|x-y\|_2^2/\sigma^2).
\]
The computational problem is to preprocess $X$ so that this mean can be
approximated without scanning the dataset at each query.  Dense random
Fourier features~\cite{rahimirecht2007} separate the dependence on $|X|$
from the query: store the average feature vector of the data, then take its
inner product with the feature vector of $y$.  For constant success
probability, $O(\eps^{-2})$ independent bounded features suffice for
additive error $\eps$.  Evaluating their dense projections, however, costs
$O(d\eps^{-2})$.  The desired improvement is to replace this product by a
sum, up to logarithmic factors.

Wagner~\cite[Def.~1.1]{wagner2026} formulates the guarantee for each fixed
query, with probability over the randomized preprocessing.  If data and
queries lie in a region of diameter $\Delta$, write
$\Delta_\sigma=\Delta/\sigma$.  His Table~1 compares the classical RFF
bound with $\wtO(d+\eps^{-4})$ from fast dimension reduction followed by
RFF~\cite[Thm.~E.2 and Cor.~E.3]{backurs2024}, and with
$\wtO(d+\Delta_\sigma^2\eps^{-2})$ from Fastfood-type
features~\cite{lss2013}.  Wagner's fast spherical embedding gives
$\wtO(d+\eps\Delta_\sigma^2+\eps^{-3})$
\cite[Thms.~1.2--1.3]{wagner2026}.  The discussion then asks the following
question.  The section number in its heading refers to the arXiv preprint;
the same question appears in Section~6 of the published ICML version.

\begin{question}[Wagner, Section~7]
\label{question:source}
Is a Gaussian KDE query-time bound $\wtO(d+\eps^{-2})$ possible with only
polylogarithmic, or no, dependence on the effective diameter $\Delta_\sigma$?
More generally, what is the optimal trade-off between $\eps$ and
$\Delta_\sigma$?
\end{question}

Theorem~\ref{thm:main} gives an affirmative answer to the existence question
with no diameter dependence.  It uses the pointwise quantifiers of
Wagner's Definition~1.1: $y$ is fixed independently of the preprocessing randomness.
The theorem is not an optimality lower bound for all possible data
structures, and it does not settle the stronger problem of simultaneous
accuracy throughout a query domain.

\subsection{Main results}

The main statements are as follows.
\begin{enumerate}[label=(\arabic*)]
\item Theorem~\ref{thm:main} gives query time
$O((d+\eps^{-2})\log(d+1)\log(2/\delta))$ and storage
$O((d+\eps^{-2})\log(2/\delta))$, independently of $|X|$ and diameter.
Preprocessing costs $|X|$ times the feature-evaluation bound.
\item Proposition~\ref{prop:block} bounds the variance of one structured
Fourier block by $5/D$ for every fixed displacement, regardless of its norm.
Lemma~\ref{lem:kdelift} transfers this estimate to an arbitrary dataset.
\item Proposition~\ref{prop:badz} gives a one-block witness explaining why
the sign-cancellation argument cannot be made uniform by choosing a
displacement after the signs are revealed.
\end{enumerate}
The computation model charges constant cost for real arithmetic and
trigonometric evaluation, as specified in Section~\ref{sec:main}.  No
finite-precision bit-complexity or empirical speedup claim is made.

\subsection{Why the diameter disappears}

The fast map shares randomness among many features.  Let $D$ be the next
power of two at least $d$, let $H$ be the normalized Walsh--Hadamard matrix,
and let $G$ and $B$ be independent diagonal matrices with independent
standard Gaussian and Rademacher entries, respectively.  After padding a
displacement to $z\in\R^D$, use
\[
 W=\sqrt D\,HGH B,
 \qquad Y(z)=\frac1D\sum_{i=1}^D\cos((Wz)_i).
\]
Two fast Hadamard transforms evaluate an entire block in
$O(D\log(D+1))$ time.  Each row is marginally standard Gaussian, so
$Y(z)$ is unbiased for $e^{-\|z\|_2^2/2}$.  The difficulty is that these
rows are correlated: their number alone does not guarantee a variance
reduction by $D$.

The useful cancellation occurs before taking a supremum over displacements.
Index coordinates by $\mathbb F_2^{\log_2 D}$.  Conditional on $B$, rows
separated by $\ell$ have projection covariance
\[
 \rho_\ell=\sum_r b_rb_{r+\ell}z_rz_{r+\ell}.
\]
Their cosine covariance is
$e^{-\|z\|_2^2}(\cosh\rho_\ell-1)$.  Bounding its growth in isolation
loses the decay of the Gaussian kernel at large distances.  Keeping that
decay, Lemma~\ref{lem:damping} gives
\[
 e^{-\|z\|_2^2}(\cosh\rho_\ell-1)
 \le \frac{2\rho_\ell^2}{(1+\|z\|_2^2)^2}.
\]
The exact identity
$\E_B\sum_{\ell\ne0}\rho_\ell^2
=2(\|z\|_2^4-\|z\|_4^4)$ now cancels the potentially large norm factor.
The resulting $5/D$ bound holds for every fixed $z$, with a constant
independent of its length.  Minkowski's inequality lifts it to the data
average even though all data points use the same map.  Independent blocks
give constant success probability, and independent median copies reduce
the failure probability to $\delta$.

\subsection{Related work and the scope of the improvement}

\paragraph{Fast kernel summation.}
In low dimension, the fast Gauss transform of Greengard and
Strain~\cite{greengard1991} evaluates Gaussian sums by series expansions,
with cost growing exponentially in $d$. In high dimension, hashing-based
estimators of Charikar and Siminelakis~\cite{charikar2017} and their
refinements~\cite{ckns2020} give multiplicative approximations with query
time sublinear in $|X|$ that depends on a lower bound on the density. The
present problem asks instead for additive error with query time independent
of $|X|$, the regime of random Fourier features~\cite{rahimirecht2007}.
Fast structured projections built from randomized Hadamard transforms
originate in the fast Johnson--Lindenstrauss transform of Ailon and
Chazelle~\cite{ailon2009}.

\paragraph{Fast structured Fourier features.}
The matrix above is a permutation-free Fastfood block without the additional
radial scaling.  Fastfood already supplies marginal Gaussianity,
unbiasedness, fast evaluation and the conditional $\cosh$ covariance
calculation~\cite[Lem.~3 and Thms.~4--5]{lss2013}.  For its usual block,
which also contains a random permutation, the published variance bound has
a remainder $C(\alpha)/n$ for $n$ frequencies at normalized distance
$\alpha$, where
\[
 C(\alpha)=6\alpha^4(e^{-\alpha^2}+\alpha^2/3).
\]
Its growth as $\alpha\to\infty$ does not give the diameter-free conclusion.
The expanded Fastfood manuscript retains this remainder and also gives a
concentration bound proportional to the displacement length
\cite[Thm.~9, Cor.~10, and Thm.~11]{lss2014}.
The contribution here is the norm-uniform completion using damping and
the exact signed autocorrelation identity, rather than a new general
Fourier-feature architecture.  The broader structured-matrix framework of
Choromanski and Sindhwani includes Fastfood and circulant or Toeplitz-like
maps; its Theorems~4.1--4.2 are stated for bounded inputs and involve
coherence and structural parameters~\cite{choromanski2016}.

\paragraph{Orthogonal features.}
Orthogonal random features reduce Gaussian-kernel estimation error through
dependence of a different kind~\cite{orf2016}.  Their scaled Haar
construction and its variance analysis should be distinguished from the
fast triple-Hadamard construction SORF.  For SORF, Theorem~3 of
\cite{orf2016} bounds bias by $6\alpha/\sqrt d$ and the accompanying
discussion leaves tight variance and concentration guarantees open.
Choromanski, Rowland, and Weller analyze structured orthogonal embeddings
for dimensionality reduction and the angular kernel~\cite{rom2017}.
Further RBF variance comparisons include a Gaussian improvement for each
fixed displacement length in sufficiently high dimension
\cite[Cor.~3.4]{geometry2018}.  These results explain important benefits of
orthogonality but do not supply the all-norm variance estimate for the
nonorthogonal Gaussian block used here.  Radial scaling also matters:
Demni and Kadri compute a Bessel-kernel expectation for Haar orthogonal
features without Gaussian radial scaling~\cite[Thm.~2]{demnikadri2024};
that model is distinct from the unbiased Gaussian features used here.

\paragraph{A signed-circulant variance claim.}
Feng, Hu, and Liao state an independent-feature variance formula for signed
circulant projections~\cite[Thm.~2, Eq.~(12)]{feng2015}.  The following
explicit calculation shows why that formula cannot substitute for the
variance proof below.  Let $d\ge2$, let $C$ be a circulant matrix generated
by independent $N(0,\tau^2)$ entries, set
$P=\diag(s_1,\ldots,s_d)C$, and take
$v=(t/\sqrt d)\mathbf1$ with $t,\tau>0$.  All coordinates of $Cv$ equal
one Gaussian variable $Z$ of variance $\nu^2=t^2\tau^2$.  Since cosine is
even,
\[
 \frac1d\sum_{j=1}^d\cos((Pv)_j)=\cos Z,
 \qquad
 \Var(\cos Z)=\frac12(1-e^{-\nu^2})^2.
\]
There is no factor $1/d$.  The zero covariance of the signed projections
does not make them independent: their joint distribution is a mixture of
Gaussian pairs.  This counterexample concerns exactly the cosine estimator
in Theorem~2; the random-phase feature map in that paper's Eq.~(9) is a
separately defined estimator.

\paragraph{Coresets and query quantifiers.}
Uniform approximation by a small data subset is a different objective.
Phillips and Tai obtain $O(\eps^{-2})$-size KDE coresets independent of
dimension and diameter~\cite{phillipstai2018}.  Direct evaluation on such
a subset still takes $O(d\eps^{-2})$ time.  For fixed $d>1$, Tai obtains
size $O_d(\eps^{-1})$~\cite{tai2022}; the hidden dependence on dimension
does not yield the high-dimensional bound sought here.  Recent work on
query-oblivious softmax-attention coresets likewise uses a simultaneous
query guarantee and a different normalized kernel sum
\cite{cohen2026}.  In contrast, the present preprocessing supports each
independently fixed query, and a fixed batch of $s$ queries by replacing
the amplification factor with $O(\log(2s/\delta))$.  A query chosen after
inspecting the random map is outside that guarantee.

\section{The pointwise KDE theorem}
\label{sec:main}

\begin{theorem}[Pointwise Gaussian KDE without diameter dependence]
\label{thm:main}
Let $d\ge1$, let $\varnothing\ne X\subset\R^d$ be finite, let $\sigma>0$, and let
\[
  k_\sigma(x,y)=\exp\left(-\frac{\|x-y\|_2^2}{\sigma^2}\right).
\]
For every $0<\eps<1$ and $0<\delta<1$, there is a randomized KDE data structure such that, for every fixed query $y\in\R^d$,
\[
  \Prb\left[
    \left|
      \frac1{|X|}\sum_{x\in X}k_\sigma(x,y)-\widetilde E(y)
  \right|<\eps
  \right]> 1-\delta.
\]
Its query time is
\[
  O\bigl((d+\eps^{-2})\log(D+1)\log(2/\delta)\bigr),
\]
where $D$ is the next power of two at least $d$.  It uses
$O((d+\eps^{-2})\log(2/\delta))$ stored real numbers.  In particular the
query time is $\wtO(d+\eps^{-2})$ and has no dependence on the effective
diameter $\Delta_\sigma$.
Its preprocessing time is
\[
 O\bigl(|X|(d+\eps^{-2})\log(D+1)\log(2/\delta)\bigr).
\]
\end{theorem}

The theorem is proved in Sections~\ref{sec:block} and~\ref{sec:kde}.  Padding vectors by zeros allows us to work in $\R^D$, where $D=2^m$ and $d\le D<2d$ for $d\ge1$.  The query-time bound counts ordinary arithmetic operations and evaluations of sine and cosine.  As in standard random-feature KDE structures, the data structure stores the empirical feature mean.

\section{A fast Gaussian block}
\label{sec:block}

Let $H$ be the normalized $D\times D$ Walsh--Hadamard matrix.  Index rows and columns by the group $\mathbb F_2^m$, so
\[
  H_{ij}=D^{-1/2}\chi_i(j),\qquad
  \chi_i(j)=(-1)^{i\cdot j}.
\]
Let $B=\diag(b_r)$, where the $b_r$ are independent random signs, and let $G=\diag(g_j)$, where the $g_j$ are independent standard Gaussian random variables.  All variables in $B$ and $G$ are mutually independent.  Define
\[
  W=\sqrt D\,HGH B.
\]
For a fixed displacement $z\in\R^D$, define the one-block estimator
\[
  Y(z)=\frac1D\sum_{i\in\mathbb F_2^m}\cos((Wz)_i).
\]
The goal of this section is to prove
\[
  \E Y(z)=e^{-\|z\|_2^2/2},\qquad
  \Var(Y(z))\le \frac{5}{D}.
\]

\begin{lemma}[Row marginals]
\label{lem:row}
For every row index $i$, conditional on $B$, the $i$th row $w_i$ of $W$ is distributed as $N(0,I_D)$.
\end{lemma}

\begin{proof}
Let $h_j^T$ denote the $j$th row of $H$.  The vectors $h_j^T B$ form an orthonormal basis, because $H$ is orthogonal and $B$ is diagonal with signs.  The $i$th row of $W$ is
\[
  w_i^T=\sqrt D\,e_i^T H G H B
       =\sum_{j\in\mathbb F_2^m}\chi_i(j)\,g_j\,h_j^T B.
\]
This is a Gaussian linear combination of an orthonormal basis with independent $N(0,1)$ coefficients, up to deterministic signs.  Hence $w_i\sim N(0,I_D)$ conditional on $B$.
\end{proof}

\begin{lemma}[Walsh covariance parameters]
\label{lem:rho}
Fix $z\in\R^D$, set $t=\|z\|_2$, and put $a=HBz$.  For $R_i=(Wz)_i$, conditional on $B$ the vector $R=(R_i)_i$ is centered Gaussian, $\Var(R_i\mid B)=t^2$, and for $i\ne k$,
\[
  \operatorname{Cov}(R_i,R_k\mid B)=\rho_{i+k},
\]
where
\[
  \rho_\ell=\sum_{r\in\mathbb F_2^m} b_r b_{r+\ell}z_r z_{r+\ell}.
\]
For $\ell=0$ this formula gives $\rho_0=t^2$.
\end{lemma}

\begin{proof}
Since $a=HBz$,
\[
  R_i=\sqrt D\sum_j H_{ij}g_j a_j.
\]
Thus
\[
  \operatorname{Cov}(R_i,R_k\mid B)
  =D\sum_j H_{ij}H_{kj}a_j^2.
\]
For $i=k$ this is $\sum_j a_j^2=\|z\|_2^2$, because $HB$ is orthogonal.  For $i\ne k$, write $\ell=i+k$ in $\mathbb F_2^m$.  Expanding $a_j=D^{-1/2}\sum_r\chi_j(r)b_rz_r$ gives
\[
\begin{aligned}
D\sum_j H_{ij}H_{kj}a_j^2
&=\sum_j \chi_{i+k}(j)a_j^2  \\
&=D^{-1}\sum_{r,s} b_rb_sz_rz_s
  \sum_j\chi_j(\ell+r+s).
\end{aligned}
\]
Walsh orthogonality makes the inner sum equal to $D$ exactly when $s=r+\ell$ and zero otherwise.  The displayed formula follows.
\end{proof}

\begin{lemma}[Cosine covariance identity]
\label{lem:coscov}
For centered jointly Gaussian random variables $U,V$ with common variance $t^2$ and covariance $\rho$,
\[
  \operatorname{Cov}(\cos U,\cos V)=e^{-t^2}(\cosh\rho-1).
\]
Consequently,
\[
  \Var(Y(z))
  =
  \frac{(1-e^{-t^2})^2}{2D}
  +\frac{e^{-t^2}}{D}\,
    \E_B\sum_{\ell\ne0}(\cosh\rho_\ell-1).
\]
\end{lemma}

\begin{proof}
The identity $\cos u\cos v=(\cos(u+v)+\cos(u-v))/2$ and the formula $\E\cos Z=e^{-\Var(Z)/2}$ for centered Gaussian $Z$ give
\[
  \E[\cos U\cos V]
  =\frac12 e^{-(2t^2+2\rho)/2}
   +\frac12 e^{-(2t^2-2\rho)/2}
  =e^{-t^2}\cosh\rho.
\]
Also $\E\cos U=\E\cos V=e^{-t^2/2}$, proving the covariance identity.

Condition on $B$ and apply the identity to the Gaussian vector $R=(Wz)_i$.  For each fixed $\ell$, exactly $D$ ordered pairs $(i,k)$ satisfy $i+k=\ell$.  Therefore
\[
  \Var_G(Y(z)\mid B)
  =\frac{e^{-t^2}}{D}\sum_\ell(\cosh\rho_\ell-1).
\]
The conditional mean is $e^{-t^2/2}$ by Lemma~\ref{lem:row}, independent of $B$, so the law of total variance introduces no additional term.  The $\ell=0$ term is
\[
  \frac{e^{-t^2}}{D}(\cosh t^2-1)
  =\frac{(1-e^{-t^2})^2}{2D},
\]
which gives the formula.
\end{proof}

\begin{lemma}[Signed autocorrelation moment]
\label{lem:second}
For fixed $z\in\R^D$ and $t=\|z\|_2$,
\[
  |\rho_\ell|\le t^2\quad\text{for every }\ell,
\]
and
\[
  \E_B\sum_{\ell\ne0}\rho_\ell^2
  =2(t^4-\|z\|_4^4)\le 2t^4.
\]
\end{lemma}

\begin{proof}
The deterministic bound follows from Cauchy--Schwarz:
\[
  |\rho_\ell|
  \le \sum_r |z_r||z_{r+\ell}|
  \le \left(\sum_r z_r^2\right)^{1/2}
       \left(\sum_r z_{r+\ell}^2\right)^{1/2}
  =t^2.
\]
For $\ell\ne0$, expand
\[
  \rho_\ell^2
  =
  \sum_{r,s}z_rz_{r+\ell}z_sz_{s+\ell}
  b_rb_{r+\ell}b_sb_{s+\ell}.
\]
The expectation over independent signs is nonzero exactly when the unordered pairs $\{r,r+\ell\}$ and $\{s,s+\ell\}$ coincide, which happens for $s=r$ or $s=r+\ell$.  Thus
\[
  \E_B\rho_\ell^2=2\sum_r z_r^2z_{r+\ell}^2.
\]
Summing over nonzero $\ell$ gives
\[
  \E_B\sum_{\ell\ne0}\rho_\ell^2
  =2\sum_r z_r^2\sum_{\ell\ne0}z_{r+\ell}^2
  =2\sum_r z_r^2(t^2-z_r^2)
  =2(t^4-\|z\|_4^4).
\]
\end{proof}

\begin{lemma}[Gaussian damping]
\label{lem:damping}
For every $a\ge0$ and every real $u$ with $|u|\le a$,
\[
  e^{-a}(\cosh u-1)\le \frac{2u^2}{(1+a)^2}.
\]
\end{lemma}

\begin{proof}
The case $a=0$ is immediate.  Assume $a>0$.  The identity
\[
  \cosh s-1=s^2\int_0^1(1-r)\cosh(rs)\,dr
\]
shows that $(\cosh s-1)/s^2$ is nondecreasing for $s>0$.  Hence, for $|u|\le a$,
\[
  \cosh u-1\le u^2\frac{\cosh a-1}{a^2}.
\]
Multiplying by $e^{-a}$ and using
\[
  e^{-a}(\cosh a-1)=\frac{(1-e^{-a})^2}{2}
\]
gives
\[
  e^{-a}(\cosh u-1)
  \le \frac{u^2}{2}\left(\frac{1-e^{-a}}{a}\right)^2.
\]
If $0<a\le1$, then $(1-e^{-a})/a\le1\le2/(1+a)$.  If $a\ge1$, then $(1-e^{-a})/a\le1/a\le2/(1+a)$.  This proves the displayed inequality.
\end{proof}

\begin{proposition}[One-block variance]
\label{prop:block}
For every fixed $z\in\R^D$,
\[
  \E Y(z)=e^{-\|z\|_2^2/2},\qquad
  \Var(Y(z))\le \frac5D.
\]
\end{proposition}

\begin{proof}
The expectation follows from Lemma~\ref{lem:row}: each row of $W$ is marginally $N(0,I_D)$, so each summand has expectation $e^{-\|z\|_2^2/2}$.

For the variance, use Lemma~\ref{lem:coscov}.  The diagonal term is at most $1/(2D)$.  For the off-diagonal term, Lemma~\ref{lem:second} gives $|\rho_\ell|\le t^2$, so Lemma~\ref{lem:damping}, with $a=t^2$ and $u=\rho_\ell$, gives
\[
\begin{aligned}
  \frac{e^{-t^2}}{D}\E_B\sum_{\ell\ne0}(\cosh\rho_\ell-1)
  &\le
  \frac{2}{D(1+t^2)^2}
  \E_B\sum_{\ell\ne0}\rho_\ell^2  \\
  &\le
  \frac{4t^4}{D(1+t^2)^2}
  \le \frac4D.
\end{aligned}
\]
Thus $\Var(Y(z))\le 1/(2D)+4/D\le5/D$.
\end{proof}

\section{From pairwise estimation to KDE}
\label{sec:kde}

For the original bandwidth $\sigma$, pad every vector by zeros and set
\[
  u_x=\sqrt2\,x/\sigma\in\R^D.
\]
For one block $W$, define the feature map
\[
  \phi_W(x)=\frac1{\sqrt D}\bigl(\cos(Wu_x),\sin(Wu_x)\bigr)\in\R^{2D}.
\]
Then
\[
  \phi_W(x)^T\phi_W(y)
  =
  \frac1D\sum_{i=1}^D\cos((W(u_x-u_y))_i)
  =
  Y(u_x-u_y).
\]
By Proposition~\ref{prop:block}, this is an unbiased estimator of $k_\sigma(x,y)$.

\begin{lemma}[KDE variance lift]
\label{lem:kdelift}
For one block and a fixed query $y$, define
\[
  \widehat E_1(y)=\frac1{|X|}\sum_{x\in X}Y(u_x-u_y).
\]
Then
\[
  \E\widehat E_1(y)=\frac1{|X|}\sum_{x\in X}k_\sigma(x,y),
  \qquad
  \Var(\widehat E_1(y))\le \frac5D.
\]
\end{lemma}

\begin{proof}
The expectation follows from
\[
  e^{-\|u_x-u_y\|_2^2/2}
  =
  e^{-\|x-y\|_2^2/\sigma^2}
  =
  k_\sigma(x,y).
\]
For the variance, write $p_x=1/|X|$ and
\[
  Z_x=Y(u_x-u_y)-e^{-\|u_x-u_y\|_2^2/2}.
\]
Then
\[
  \widehat E_1(y)-\E\widehat E_1(y)=\sum_{x\in X}p_xZ_x.
\]
Minkowski's inequality in $L_2$ gives
\[
  \left\|\sum_xp_xZ_x\right\|_{L_2}
  \le \sum_xp_x\|Z_x\|_{L_2}
  \le \sum_xp_x\sqrt{5/D}
  =\sqrt{5/D}.
\]
Squaring gives the variance bound.  No independence among the $Z_x$ is required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let
\[
  q=\max\left\{1,\left\lceil\frac{20}{\eps^2D}\right\rceil\right\}.
\]
One constant-success copy of the data structure uses $q$ independent blocks
$W_1,\ldots,W_q$, each with fresh mutually independent sign and Gaussian
diagonals, and the concatenated feature map
\[
  \phi(x)=\frac1{\sqrt q}\bigl(\phi_{W_1}(x),\ldots,\phi_{W_q}(x)\bigr).
\]
The stored vector is the empirical feature mean
\[
  F_X=\frac1{|X|}\sum_{x\in X}\phi(x).
\]
On query $y$, the copy returns $F_X^T\phi(y)$, equivalently the average of the $q$ independent one-block KDE estimates.

By Lemma~\ref{lem:kdelift} and independence of the blocks,
\[
  \Var(F_X^T\phi(y))\le \frac{5}{qD}\le \frac{\eps^2}{4}.
\]
Chebyshev's inequality gives failure probability at most $1/4$ for additive
error $\eps$.  Choose an odd integer
$L\ge C\log(2/\delta)$, for a sufficiently large absolute constant $C$, use
$L$ mutually independent constant-success copies, and return the median of
their estimates.  A standard Chernoff bound shows that the median fails with
probability at most $\delta/2$.  In particular, its success probability is at
least $1-\delta/2>1-\delta$, as required by the strict inequality in the
source definition.

For one block, computing $Wu_y=\sqrt D\,HGHBu_y$ uses two fast Walsh--Hadamard transforms and diagonal multiplications, for time $O(D\log D)$.  The trigonometric evaluations and inner-product contribution cost $O(D)$.  Since
\[
  qD\le D+20\eps^{-2}
\]
and $D<2d$ for $d\ge1$, one constant-success copy has query time
\[
  O\bigl((d+\eps^{-2})\log(D+1)\bigr).
\]
Median amplification multiplies this by $O(\log(2/\delta))$.  The
concatenated feature mean and the random diagonal entries require
$O((d+\eps^{-2})\log(2/\delta))$ stored real numbers.  Computing and
accumulating these features for every point of $X$ takes
\[
 O\bigl(|X|(d+\eps^{-2})\log(D+1)\log(2/\delta)\bigr)
\]
preprocessing time.  The construction and proof never use a diameter bound
on the data or query region, so no $\Delta_\sigma$ dependence appears.
\end{proof}

\begin{corollary}[Fixed finite query batches]
Let $y_1,\ldots,y_s$ be fixed independently of the preprocessing randomness.
Running the data structure with per-query failure probability $\delta/s$
answers all $s$ queries correctly with probability at least $1-\delta$, with
per-query time multiplied only by the factor $O(\log(2s/\delta))$ in the
median step.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:main} to each fixed $y_j$ with failure probability $\delta/s$ and take a union bound.
\end{proof}

\section{Why the statement is pointwise}
\label{sec:uniform}

The proof above uses cancellation in the random signs $B$ for each fixed displacement $z$ before the preprocessing randomness is sampled.  It does not imply that a single realized block has small variance uniformly over all possible directions.  The following calculation makes the distinction explicit.

\begin{proposition}[A one-block nonuniformity witness]
\label{prop:badz}
Fix a realization of the sign matrix $B$ in one Fastfood block, leaving $G$
random.  For any $t>0$,
define $z\in\R^D$ by
\[
  z_r=t\,b_r/\sqrt D.
\]
Then $\|z\|_2=t$, every nonzero signed autocorrelation satisfies $\rho_\ell=t^2$, and
\[
  Y(z)=\cos(tg_0),
\]
where $g_0$ is the Gaussian diagonal entry indexed by the trivial Walsh character.
\end{proposition}

\begin{proof}
The norm identity is immediate.  For $\ell\ne0$,
\[
  \rho_\ell
  =
  \sum_r b_rb_{r+\ell}
  \left(t b_r/\sqrt D\right)
  \left(t b_{r+\ell}/\sqrt D\right)
  =
  t^2.
\]
Also $Bz=(t/\sqrt D)\mathbf 1$, so $HBz=te_0$, where $e_0$ is the coordinate of the trivial Walsh character.  Therefore
\[
  Wz=\sqrt D\,HG(te_0)=\sqrt D\,t g_0 H e_0=tg_0\mathbf 1,
\]
and every cosine summand equals $\cos(tg_0)$.
In particular,
\[
 \Var_G(Y(z))=\frac12\left(1-e^{-t^2}\right)^2,
\]
which is bounded away from zero for fixed $t>0$ independently of $D$.
\end{proof}

Thus the theorem should not be read as a uniform guarantee over a continuum
of queries after the randomness is fixed, nor as an adaptive guarantee for
queries chosen after inspecting the random structure or as a function of
earlier answers.  This matches the pointwise quantifiers in
\cite[Def.~1.1]{wagner2026}.
Proposition~\ref{prop:badz} concerns one realized block only.  It is not a
lower bound for the average of independent blocks or for the median-amplified
data structure in Theorem~\ref{thm:main}; it only shows that the signed
autocorrelation cancellation cannot be upgraded to a uniform one-block claim.

\end{document}